%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}\usepackage[utf8]{inputenc}
\usepackage[left=26mm,right=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Chunqing Liu and Chuyu Liu},pdfsubject={CC BY 4.0}}
\hypersetup{pdftitle={Simultaneous Bounded-Pole Realization of Marked Integral Quotients on a Single Smooth Proper Curve over Z\textunderscore p},pdfkeywords={Common realization, mixed characteristic, bounded poles, marked quotients, ideal cosets, Helly number}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\makeatletter
\def\ps@licensed{\let\@oddhead\@empty\let\@evenhead\@empty
\def\@oddfoot{\normalfont\rlap{\footnotesize\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\title{Simultaneous Bounded-Pole Realization\\of Marked Integral Quotients on a Single\\Smooth Proper Curve over $\mathbb Z_p$}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\begin{document}
\maketitle\thispagestyle{licensed}
\begin{abstract}
We construct systems of normalized $p$th roots of unity on a single smooth proper curve over $\mathbb Z_p$ whose marked quotient algebras realize all translates of Cartesian powers of ideals inside the corresponding power of the maximal ideal of a truncated polynomial ring, together with their inclusions and nonempty finite joins. Individual branches have the same integral algebra and induce the same maps on every torsion layer; their joint algebras with the common marking distinguish the specified ideals and offsets. For fixed $p$ and height $s$, the curve has genus $p^s+1$ and each pole bound has degree at most $p^{s+1}+2$, independently of the numbers of variables, outputs and branches. At $p=2$, $s=1$, degree four is both sufficient on an explicit genus-three curve and necessary on any positive-genus curve in this model. For $n$ basic labels the sharp Helly number for a common witness retaining the full basic algebra is one more than the central coefficient of $(1+z+\cdots+z^{p-1})^n$. We also recover the marked quotient from finite coefficient-ring tests when its common source is given.
\end{abstract}

\input{introduction}

\input{top-slice}

\input{principal-parts}

\input{binary}

\input{compatibility}

\input{recognition}
\input{example}

\end{document}

%% file: introduction.tex
\section{A category on one curve}\label{sec:intro}
A system of functions can have just one geometric point and still distinguish a large number of integral identifications. Consider functions with bounded poles on a curve over $\mathbb Z_p$, normalized to be $1$ at a marked point, whose $p$th powers are $1$. On a field there is no choice of function on a geometrically integral curve with this normalization. On a ring with torsion there is. Our question concerns not a single such system, but what happens when several systems must report the \emph{same} values for designated functions. Can the maps between their integral solution algebras vary while the maps seen separately on all their torsion layers stay fixed?

Write $R=\mathbb Z_p$, $k=\mathbb F_p$, $s,n,b\ge1$, $q=p^s$, and put
\[
 T=k[a_1,\ldots,a_n]/(a_1^p,\ldots,a_n^p),\quad
 \mathfrak m=(a_1,\ldots,a_n),\qquad
 w=[z^{\lceil n(p-1)/2\rceil}](1+z+\cdots+z^{p-1})^n .
\]
For a finite augmented $R$-algebra $E=R\oplus N_E$ with torsion augmentation ideal, put $J_j(E)=E/(pE+E[p^j])$, where $E[p^j]$ denotes additive torsion killed by $p^j$ and $E[p^0]=0$. This is a quotient \emph{algebra}, not the multiplication inherited by a subgroup inside $E/p^{j+1}E$. We use the following definition throughout.

\begin{definition}[Presentations and their markings]
A presentation on a pointed smooth proper $R$-curve $(X,y)$ with geometrically integral fibres consists of finitely many named sections $U$ of $\mathcal O(D_U)$, for effective horizontal Cartier divisors $D_U$ disjoint from $y$. On every commutative $R$-algebra $S$ the equations are $U(y)=1$, $U^p=1$ and finitely many multiplicative word equalities, all read on $X_S$. A bound on a named product is imposed by adding a label with that bound and its defining equality. An output is a label retained in the common presentation; auxiliary labels need not be shared. An arm is a presentation together with its map from the common coordinate algebra. The degree cost is $\max_U\deg D_U$, including named products, not the sum of the bounds.
\end{definition}

A geometric input from Liu and Liu \cite[Theorems~1.1--1.2 and Corollary~1.3]{LL} is essential. These functors have finite augmented coordinate algebras. For fixed disjoint finite \'etale pole supports, $J_j$ is the special-fibre solution algebra obtained by dividing the pole multiplicities by $p^j$ and rounding down. Source Frobenius pulls functions back, leaving test coefficients unchanged. For arbitrary moving horizontal bounds this rounded algebra still surjects onto $J_j$. In particular a quotient can lose products invisible to separate tangent tests. We use these precise layer results; our concern is to realize a whole family of prescribed integral arrows and their pushouts.

\begin{theorem}[Uniform geometric realization]\label{th:main}
For each $p,s$ there is a pointed curve of genus $q+1$ over $R$ on which the following hold for every finite $n,b$. There is a basic algebra $A=A_n$ with $p^{s+1}N_A=0$, $J_s(A)=T$ and a $T$-linear isomorphism $\iota:\mathfrak m\longrightarrow p^sN_A$. There are a common presentation with algebra $C$ and, simultaneously for every $f\in\mathfrak m^{\times b}$, an arm with \emph{the same} algebra $A$ and map
\begin{equation}\label{eq:arms}
 C=A[y_1,\ldots,y_b]/(py_\nu,y_\nu^p:1\le\nu\le b),
 \quad \pi_f|_A=\mathrm{id},\quad \pi_f(y_\nu)=-c^{-1}\iota(f_\nu)
\end{equation}
for one fixed unit $c\in R^\times$. All the $J_j(\pi_f)$ agree. Allowing the number of labels to grow, the degree cost is at most $qp+2$. For $(p,s)=(2,1)$ it can be taken to be four on $Y^2+Y=t^7-t$, and four is the least possible cost for realizing the family on a positive-genus curve in this model.
\end{theorem}

The finiteness of the field is useful here: choosing an arm for every $f$ uses only finitely many presentations for each $n,b$. The superscript $\times b$ always means Cartesian power. Write $\mathcal R_{A,s,b}$ for the following \emph{specified} category: its objects are augmented $C$-algebras $C\to X'$ for which
\begin{equation}\label{eq:conditions}
 A\twoheadrightarrow X',\qquad A/p^sA\xrightarrow{\ \sim\ }X'/p^sX',
 \qquad y_\nu\longmapsto0\ \bmod p^sX'
\end{equation}
and its arrows are augmented $C$-algebra homomorphisms. A \emph{lossless common witness} for objects $X_i'$ is one $\pi_f$ such that $A_{\pi_f}\to X_i'$ exists for every $i$. Thus one keeps the full basic algebra in the source of every arrow; the ever-present constant-one point is not such a requirement.

\begin{theorem}[Marked quotients and common witnesses]\label{th:cat}
The category $\mathcal R_{A,s,b}$ is equivalent to the poset, under inclusion, of $f+H^{\times b}\subseteq\mathfrak m^{\times b}$ for ideals $H\subseteq\mathfrak m$. Its objects, arrows and pushouts for all nonempty finite subfamilies are attained together by the arms of \eqref{eq:arms}. An object of direction $H$ needs exactly $1+\lceil\mu(H)/b\rceil$ raw arms at minimum, where $\mu(H)=\dim_k H/\mathfrak mH$. A finite family admits a lossless common witness if every subfamily of at most $w+1$ objects does; the bound is sharp. For a finite augmented target with local special algebra of residue field $k$, two finite types of test ring recognize the category when $A,C$ and their markings are supplied and a finite annihilator test reconstructs the full marked object.
\end{theorem}

\paragraph{Where the numerical bound comes from.}
The maximum $\mu(H)$ for this monomial complete intersection is classical: see Watanabe \cite[Lemma~2.4 and Proposition~2.5]{Wat}, the product-of-chains decomposition of de Bruijn, van Ebbenhorst Tengbergen and Kruyswijk \cite{Chains}, and Harima, Wachi and Watanabe \cite[arXiv version, Propositions~6--8]{HWW}. Already at the module level, the generator bound implies the corresponding ideal-coset Helly bound by the distributive law of Brodskii and Wisbauer \cite[Theorem~6.17(ii)]{BW}; for several outputs one intersects independently in each coordinate. Helly numbers for subgroup cosets, including the independent hyperplane example, were studied by Domokos and Szab\'o \cite[Lemma~2.2 and Corollary~2.3]{DS}. An annihilator-coset obstruction in $k[x,y]/(x^2,y^2)$ for $k=\mathbb F_2$ is given by Dabrowski \emph{et al.}\ \cite[\S3.2]{DJ}. Appendix~\ref{app:example} describes this triple on the curve. These precedents concern the algebraic constraints; the geometric issue is to realize them, with their maps, over $\mathbb Z_p$ on one bounded-pole curve. The abstract common recovery by quotient factorization in Ma \cite[Theorem~4.14]{Ma} is likewise distinct from specifying the integral coefficient of each named function here. No comparison between unmarked source categories is required or obtained.

%% file: top-slice.tex
\section{The top integral slice and the prescribed maps}\label{sec:slice}
For any such $E$, multiplication by $p^j$ gives an additive isomorphism $J_j(E)\simeq p^jE/p^{j+1}E$: if $p^jx=p^{j+1}y$ then $x-py\in E[p^j]$. Consequently $J_j(E)=k$ implies $p^jN_E=0$ by Nakayama. Moreover $J_j(E\otimes_R F)=J_j(E)\otimes_k J_j(F)$ for two independent presentations. The natural map from right to left is onto; a cyclic summand of length $\ell$ contributes a line precisely when $\ell>j$ (give the free summand length $\infty$). The tensor of two summands has their minimum length, proving equality of dimensions. This argument is only for tensors over $R$.

\begin{lemma}\label{lem:slice}
Suppose $J_s(A)=T$ and $p^{s+1}N_A=0$. For $f\in\mathfrak m$ choose a lift $\widehat f\in N_A$. Then $\iota(f)=p^s\widehat f$ is an isomorphism $\mathfrak m\simeq p^sN_A$ as an $A$-module, with action on the left through $T$. The target is square-zero and killed by $p$. Its $A$-ideals are precisely $\iota(H)$ for ideals $H\subseteq\mathfrak m$. For $Q_H=A/\iota(H)$ the map on layers is an isomorphism at $j\ne s$ and at $j=s$ is $T\to T/H$. In the torsion group, exactly $\dim_kH$ summands of length $s+1$ are shortened to length $s$.
\end{lemma}
\begin{proof}
Apply the preceding kernel calculation to $N_A$. An element in $pA+A[p^s]$ kills its top slice, and $2s\ge s+1$. This gives linearity, the ideal correspondence, and the square-zero assertion. In a cyclic decomposition, $p^sN_A$ consists of the top lines of the length-$(s+1)$ summands. A change of basis over $k$ that puts $\iota(H)$ into coordinate position lifts to an invertible change among those cyclic summands. The asserted layer comparisons follow from their dimensions, surjectivity, and the identification of the top slices.
\end{proof}

We next construct \eqref{eq:arms}. Readers interested first in the consequences for compatibility may pass to Section~\ref{sec:poset}; its only geometric input is that the maps in \eqref{eq:arms} have actually been obtained on one curve.

\section{Writing elements of the top slice on a fixed curve}\label{sec:curve}
\subsection{Two principal-part coordinates}
Put $g=q+1$. Take the smooth proper double cover obtained by completing
\[
 Y^2+Y=F(t),\qquad F(0)=F(1)=0,\qquad F \text{ monic},\quad \deg F=2g+1.
\]
Here is one existence argument. In characteristic two any such polynomial gives a smooth affine special fibre. In odd characteristic choose a monic $F$ over $k$ with these two values for which $1+4F$ is squarefree. Among uniformly chosen $F$, a prescribed irreducible $P_0\ne t,t-1$ of degree $d\le g-1$ divides $1+4F$ twice with probability $p^{-2d}$ by interpolation modulo $t(t-1)P_0^2$. For degree $g$ there is at most one such $F$ per $P_0$, since $1+4F=P_0^2(4t+c_0)$ and its constant term fixes $c_0$. There are $p^{2g-1}$ choices of $F$ and at most $p^d/d$ monic irreducibles of degree $d$. Thus the total bad proportion is at most $\sum_{d\ge1}p^{-d}/d+p^{1-g}/g<1$. Lift the coefficients preserving the two exact values (lift $F/t(t-1)$). In the chart $z=1/t$, $v=Y/t^{g+1}$ the right side of $v^2+z^{g+1}v=zF^*(z)$ has $F^*(0)=1$. The point $o$ above infinity is smooth. The odd pole of $F$ rules out an Artin--Schreier split in characteristic two; in odd characteristic the odd-degree squarefree discriminant rules out a square. The cover has direct image $\mathcal O\oplus\mathcal O(-g-1)$ over the projective line, by the two displayed charts. It is proper, flat and smooth over $R$ (the nonsmooth locus has closed image and misses the special point), with geometrically integral fibres of genus $g$.

Let $x=(0,0)$, $x^*=(0,-1)$, $w_0=(1,0)$ and $y=(1,-1)$. Put $D=x+x^*$ and $G_0=t^{-1}-1$. The four sections are pairwise disjoint; $y$ is the base point. For $0\le d\le q$, the double-cover splitting gives $H^0(X_S,\mathcal O(dD))=S\langle1,t^{-1},\ldots,t^{-d}\rangle$ for every $S$. Give the $n$ independent labels $U_j$ the pole bound $qD$. By the fixed-pole theorem and the tensor calculation,
\begin{equation}\label{eq:basic}
 J_s(A)=T,\qquad \bar U_j=1+a_jG_0^q,\qquad p^{s+1}N_A=0 .
\end{equation}
Indeed a normalized section of $D$ has just the coefficient of $G_0$ as parameter, with $p$th power zero in the special-fibre algebra; rounding $qD$ at $s+1$ leaves no poles.

Put $h=q+1$, $M=q(p-1)+1$, $L=Mx+o$, and $L_1=x+qw_0+o$. For a Laurent series write $[G]_\ell$ for its $t^{-\ell}$ coefficient at $x$ and $\rho(G)$ for its simple-pole coefficient at $o$ in a fixed parameter. The four low bounds $qx+o$, $(q+1)x$, $qw_0+o$, $x+qw_0$ on the special fibre have only constants and zero $H^1$. Indeed a regular differential is $P(t)\,dt/(2Y+1)$, $\deg P<g$; at an odd-characteristic branch point use $dY/F'(t)$. Its vanishing at $x,w_0$ imposes the indicated powers of $t,t-1$, and vanishing at $o$ kills the coefficient of $t^{g-1}$. These claims follow also from $\operatorname{div}(dt/(2Y+1))=(2g-2)o$, computed in the infinity chart. For each low bound of degree $g$ the $g$ conditions are independent; Riemann--Roch gives the assertions. The exact sequences for adding principal parts, base change and normalization at $y$ now give bases after \emph{every} base change:
\begin{align}
 H^0(L-y)&=\langle G_h,\ldots,G_M\rangle,\quad [G_i]_\ell=\delta_{i\ell}\ (h\le\ell\le M),\nonumber\\
 H^0(L_1-y)&=\langle G_1\rangle,\qquad [G_1]_1=1,\quad c=\rho(G_1)\in R^\times .\label{eq:spaces}
\end{align}
Here $H^0(L-y)$ abbreviates $H^0(X,\mathcal O(L-y))$; each $G_i$ has pole order at most $i$ at $x$. Also $\rho(G_h)$ is a unit: otherwise its reduction would be a nonconstant section of $(q+1)x$; the assertion about $c$ follows using $x+qw_0$. A label $1+dG_1$ has algebra $R[d]/(pd,d^p)$: read the descending pole orders in its $p$th power; equivalently all $\binom{p}{i}d^i$ vanish for $1\le i\le p$. The same holds for $1+dG_0$ by the pole at $x$. The fixed-pole formula at layer $s$ for $L,L_1,D$ rounds to $(p-1)x,w_0,0$; these bounds have only constants (they lie below the low bounds). Hence all auxiliary augmentation ideals are killed by $p^s$.

%% file: principal-parts.tex
\subsection{From one digit to a polynomial}\label{sub:signals}
Work first modulo $p^{s+1}$. We solve for each new label over the universal basic algebra $A'=A/p^{s+1}A$ and check uniqueness under arbitrary base change. The image $I$ of $p^sN_A$ is square-zero, killed by $p$, and its coefficient action factors through $T$. For a solution $V$ with increment in $I$ let $\sigma(V)=\rho(V-1)$. It is an element of $I$.

\paragraph{Seed.}
Choose $j$ and $\lambda\in k$. Write $\epsilon=p^s[\lambda]$ for any fixed digit lift and let $z_\lambda$ be the section through $x$ with $t=\epsilon$, supplied by Hensel's lemma. Introduce $V=1+\sum_{i=h}^M b_iG_i$ and impose on $U_jV$ the bound $(q-1)x+z_\lambda+qx^*+o$. At $x$ this means that $(1-\epsilon/t)U_jV$ has no rows of order $\ell\ge h$. The equations for $h\le\ell\le M$ have matrix $N-\epsilon N'$, where $N_{\ell i}=[U_jG_i]_\ell$, $N'_{\ell i}=[U_jG_i]_{\ell-1}$. The augmentation of $N$ is the identity. Since the special fibre of $A$ is local Artin with only the constant geometric point, its augmentation ideal modulo $p$ is nilpotent; hence $N$ is invertible over $A'$. As $\epsilon^2=0$, the unique solution to these rows is
\begin{equation}\label{eq:seed}
 (b_i)=\epsilon[U_j]_q N^{-1}e_h,\qquad
 \sigma(V)=\iota(\lambda F_j),\quad
 F_j=a_j\rho(H_j),\quad H_j=\sum_{i=h}^M(\bar N^{-1}e_h)_i\bar G_i .
\end{equation}
A bar on coefficients of $A$ denotes passage to $T$; on coefficients of the fixed geometric functions it denotes reduction to $k$. Indeed $[U_j]_q$ lies in $N_A$ and reduces to $a_j$. Hence the $b_i$ lie in $I$. At $a_j=0$, $H_j=\bar G_h$, so $F_j$ is $a_j$ times a unit in $k[a_j]/a_j^p$.

The remaining rows are important. In $T$, $\bar N=1+a_j N_1$; $(N_1)_{\ell i}=0$ when $\ell>i+q$, since $G_0^qG_i$ has order at most $i+q$. In the finite geometric series for $\bar N^{-1}$, the coefficient of $a_j^t$ in $H_j$ has order at most $h+qt$, and multiplication by $\bar U_j=1+a_jG_0^q$ preserves that estimate degree by degree. The external $a_j$ in \eqref{eq:seed} kills all terms with $t>p-2$. Thus no row above $h+q(p-2)=M$ survives in the correction. The other term $\epsilon U_j/t$ has order at most $h$. All rows are satisfied, not only the invertible square block. At $x^*,o$ the product has the stated bound, and the solved $V$ has $p$th power $1$ since $pI=I^2=0$.

\paragraph{Transfer and multiplication.}
Suppose $\sigma(V)=\iota(v)$. Give $K_1=1+dG_1$ bound $L_1$, and require $VK_1$ to be regular at $o$ (elsewhere use $(M+1)x+qw_0$). The simple coefficient is $\iota(v)+(c+\xi)d$ with $\xi\in I$. Thus $d=-\iota(v)/c$; higher cross terms then vanish. This yields $K_1(v)$ uniquely. Direct multiplication of two such short outputs writes $v+v'$ because $I^2=0$: impose $K_1(v)K_1(v')=K_1(v+v')$. Inversion is enforced by a product equal to $1$. To transfer to a label of bound $D$, first invert $K_1(v)$ and require its product with $K_0=1+zG_0$ to be regular at $x$. Its simple coefficient is $\iota(v)/c+(1+\xi')z$, $\xi'\in I$. It follows that $K_0=1-c^{-1}\iota(v)G_0$. The minus sign matters for odd $p$.

Now take a new $V$ and bound $K_0U_jV$ by $qx+(q+1)x^*+o$. Its $h,\ldots,M$ block is $N$ up to coefficients in $I$; the term from $K_0U_j$ is $-c^{-1}\iota(v)[U_j]_q e_h$. Thus the unique solution and its output are
\[
 b_i=\iota\big(v a_j(\bar N^{-1}e_h)_i/\bar c\big),\qquad
 \sigma(V)=\iota(vF_j/\bar c).
\]
The perturbation kills this solution. The function $G_0U_j$ has pole order at most $q+1$, and the same $a_j$-degree estimate as above bounds every remaining pole at $x$ by $M$ before the block equations are imposed. The allowed bounds at $x^*$ and $o$ follow from the individual factors. This reasoning applies also when $v$ involves $a_j$.

\paragraph{Assembly and descent to integral coefficients.}
For every nonzero exponent vector $0\le\alpha_i<p$ the seed followed by $|\alpha|-1$ multiplications writes
\[
 \iota(\lambda_\alpha E_\alpha),\qquad
 E_\alpha=\bar c^{\,1-|\alpha|}\prod_j F_j^{\alpha_j}.
\]
Each $E_\alpha$ is a nonzero scalar times $a^\alpha$ plus higher-degree terms. They form a basis of $\mathfrak m$. Write $f_\nu$ in that basis, use all the seeds including zero digits, add, and retain only the $b$ reported labels $K_1(f_\nu)$ along with the basic labels in the common presentation. All other labels are local to one arm. The layout is fixed before choosing the digits. The resulting independent common outputs have precisely the algebra $C$ in \eqref{eq:arms}.

Before the equations on words are imposed, the independent-label algebra has augmentation killed by $p^{s+1}$: expand its tensor product using $E=R\oplus N_E$. Naming a word with its defining equation merely imposes membership in the specified bound and adds no independent coordinate after elimination. The resulting quotient has the same exponent bound. On any $R/p^{s+1}$-algebra the unit equations used above force exactly the displayed solution for the auxiliaries; conversely all rows, normalization and power equations hold for it. Hence projection to the basic labels is an augmented isomorphism modulo $p^{s+1}$, with the asserted outputs. Every augmented algebra $E$ under consideration satisfies
\[
 E=R\times_{R/p^{s+1}}(E/p^{s+1}E)
\]
by the same splitting. This functorial identity restores the integral maps without any lifting assumption on test rings. The individual degrees for $U,V,K_1,K_0$ are $2q,q(p-1)+2,q+2,2$. Those of the seed, the transfer at $o$, the transfer at $x$, and the multiplier are $2q+1,qp+2,q+2,2q+2$, respectively. The transfer at $x$ uses the bound $qw_0+o+x^*$; addition uses only a word equality. All are at most $qp+2$. This proves the general part of Theorem~\ref{th:main}. The improvement to four uses both branches simultaneously (Section~\ref{sec:four}).

%% file: binary.tex
\section{Four poles counted with multiplicity}\label{sec:four}
Specialize to $R=\mathbb Z_2$, $q=2$ and $Y^2+Y=t^7-t$. Keep $D,x,x^*,w_0,y,o,G_0$ as above. With $z=t^{-1}$, the infinity equation is $v^2+z^4v=z-z^7$; smoothness and the direct image $\mathcal O\oplus\mathcal O(-4)$ give the required genus-three curve. By the basis of $H^0(2D)$, $U_j=1+v_jG_0+u_jG_0^2$. Comparing coefficients of the distinct highest pole orders in $U_j^2=1$ gives
\[
 A=A_1^{\otimes_R n},\qquad A_1=R[u,v]/(u^2,\,2v,\,v^2+2u).
\]
This is the pullback of the projective-line example in \cite[\S1, following Theorem~1.1]{LL}. Indeed the fourth equation $2uv=0$ follows from $2v=0$. As an $R$-module $A_1=R\oplus(\mathbb Z/4)u\oplus(\mathbb Z/2)v\oplus(\mathbb Z/2)uv$: consider $R[u]/u^2$ adjoined a root of the monic polynomial $v^2+2u$; then $2v=0$ kills $2v,2uv,4u$ and their multiples. In particular $\iota(a_j)=2u_j$. Each $2u_j$ kills $u_j,v_j$; coefficients in $2N_A$ need not themselves vanish. For example $2u_1u_2$ is nonzero in a cyclic summand of length two.

\paragraph{Four sections of degree-four bounds.}
In the order indicated below choose the following normalized functions:
\[
\begin{array}{cl}
3x+o&G_x=(Y+1-t-t^2)/t^3+2,\\
3x^*+o&G_* =(-Y-t-t^2)/t^3+1,\\
2x+w_0+o&G_2=(Y+1-t+t^2)/(t^2(t-1))+5,\\
x+2w_0+o&G_1=(Y+1+6t(t-1))/(t(t-1)^2)-21 .
\end{array}
\]
The regular differentials on the special fibre are $dt,t\,dt,t^2dt$. For $3x,3x^*,2x+o,2x^*+o,2x+w_0,x+2w_0,x+w_0+o,2w_0+o$ the three vanishing conditions on their coefficients are independent. Thus each degree-three bound has $h^0=1$, $H^1=0$. It follows as in \eqref{eq:spaces} that each displayed function spans the corresponding normalized section space under every base change. To check the formulas, at $x^*$ one has $Y=-1+t+t^2+2t^3+O(t^4)$, and at $y$, $Y=-1-6(t-1)+15(t-1)^2+O((t-1)^3)$. These expansions give the cancellations and the prescribed value zero; at $x,x^*$ the respective cubic leading coefficients of $G_x,G_*$ are $1$. The coefficient $[G_1]_1$ at $x$ is $1$. At $o$ with parameter $v=Y/t^4$ the simple readings are $1,-1,1,1$. Each label $1+bG$ has equations $2b=b^2=0$ by the top two pole orders at $o$. The short label $1+bG_0$ has the same equations by the pole at $x$.

\paragraph{A calculation on both branches.}
Work modulo $4$. For $\lambda\in\mathbb F_2$, take the sections $z,z^*$ above $t=\epsilon=2[\lambda]$ through the respective special points. Write $V_x=1+b_xG_x$, $V_*=1+b_*G_*$. Requiring $U_jV_xV_*$ to have bound $x+z+x^*+z^*$ gives the unique solution $b_x=b_*=2[\lambda]u_j$. To see existence, set $b$ to this value. As $bu_j=bv_j=b^2=0$, the product equals $U_j+b(G_x+G_*)$. On both branches the third row after multiplication by $1-\epsilon/t$ is $b-\epsilon u_j=0$ and the higher rows vanish. The simple poles at $o$ cancel. Conversely near $x$ remove $V_*$ as a regular unit (its square is one); the third row for $b_x$ has coefficient $[(1-\epsilon/t)U_jG_x]_3=1$ modulo the nilpotent ideal $(2,u_j,v_j)$. Thus it determines $b_x$ over every test algebra. Interchange the branches for $b_*$. This does not assume in advance that two unknown coefficients have zero product.

For multiplication take a solved $K=1+\iota(v')G_0$ and impose bound $2D$ on $KU_jV_xV_*$. The proposed coefficients are $b_x=b_*=\iota(v'a_j)$. Expanding in the actual top slice gives
\[
 U_j+\iota(v')G_0+
 \iota(v'a_j)(G_0^3+G_x+G_*).
\]
Indeed $\bar G_x+\bar G_*=t^{-3}+1$ and $\bar G_0^3+\bar G_x+\bar G_*=t^{-2}+t^{-1}$ over $\mathbb F_2$, so the bound holds at both branches and at infinity. The same third-row argument applies with $KU_j$ in place of $U_j$, since $K-1$ has nilpotent coefficients. This proves uniqueness for the multiplication step.

\paragraph{Short transfers.}
Move a solved $V_x$ through $W_2=1+b_2G_2$, $W_1=1+b_1G_1$, and $K=1+zG_0$, using the first three bounds in the following list; the last two copy and add short inputs:
\[
\begin{array}{c|ccccc}
 &V_xW_2&W_2W_1&W_1K&KK'&KK'K''\\ \hline
 D_{\rm word}&3x+w_0&2x+2w_0&2w_0+o+x^*&2x^*&3x^*\\
 \text{pole removed}&o&o&x&x&x
\end{array}
\]
In each case the simple row is $\sigma+(c'+\xi)b=0$, $c'$ odd, $\xi\in2N_A$, with the known coefficients in $2N_A$. Its unique solution is there too. Products of increments then vanish, and at other points taking the maximum of individual pole orders suffices. A sign or odd factor acts trivially on $2N_A$. Thus the first three transfers preserve their coefficient, and the last adds its two input coefficients. In the third transfer the roles of $W_1$ and $K$ can be reversed to report the final $W_1$ coefficient. The seed, multiplication and addition now write every squarefree monomial and hence every $f$. The same mod-$4$ restoration used in Section~\ref{sub:signals} proves \eqref{eq:arms} integrally. No large common label is hidden: only the basics and final $W_1$ labels are shared.

\paragraph{The converse bound.}
If every label has degree at most three, then $\deg\lfloor\bar D_U/2\rfloor\le1$ for each label, even for moving horizontal bounds. A nonconstant function with at most one simple pole would give a degree-one map from the smooth positive-genus special fibre to the projective line. Thus the rounded one-label zero-at-base-point section space vanishes; this stays true over arbitrary $k$-algebras by flatness over $k$. The rounded solution algebra is $k$, and \cite[Corollary~1.3]{LL} gives $J_1=k$ even in the presence of word equations. This contradicts $J_1(A)=T$ for $n\ge1$. The preceding construction attains four and completes the proof of Theorem~\ref{th:main}. Neither minimal genus nor an optimal sum of all pole degrees is asserted.

%% file: compatibility.tex
\section{The integral marked poset and its Helly number}\label{sec:poset}
We now use the geometric arms to prove the first parts of Theorem~\ref{th:cat}. For brevity put $\delta=-1/c$. Let $C\to X'$ satisfy \eqref{eq:conditions}. The kernel of $A\to X'$ lies in $p^sA\cap N_A=p^sN_A$, since it acts as zero on the residue at precision $p^s$ and on the augmentation. By Lemma~\ref{lem:slice} it is $\iota(H)$ for exactly one ideal $H\subseteq\mathfrak m$. In $X'=Q_H$ the image of $y_\nu$ lies in $p^sX'\cap N_{X'}=p^sN_{X'}\simeq\mathfrak m/H$; write it as $\delta\iota(f_\nu)$ modulo $\iota(H)$. Conversely every tuple of such classes gives a marked algebra satisfying \eqref{eq:conditions}, since $p$ and products of two such outputs act by zero. A $C$-map is forced on the surjective image of $A$. It exists exactly under the following conditions, and then is unique:
\begin{equation}\label{eq:order}
 (H,f)\longrightarrow(J,g)
 \quad\Longleftrightarrow\quad H\subseteq J,\quad f-g\in J^{\times b}
 \quad\Longleftrightarrow\quad f+H^{\times b}\subseteq g+J^{\times b}.
\end{equation}
In particular there are $p^{b(\dim_k\mathfrak m-\dim_kH)}$ marked isomorphism classes for a fixed $H$. This counts marks, not underlying rings.

\paragraph{Realizing the order, not only its vertices.}
For a nonempty family of raw arms $\pi_{f_i}$ choose $i_0$ in it. Their pushout over $C$ identifies the copies of $A$ and then equates their $b$ outputs. Its kernel in $A$ is $\iota(H)$ with
\[
 H=(f_{i,\nu}-f_{i_0,\nu}:i,\ 1\le\nu\le b);
 \qquad \text{the retained coset is } f_{i_0}+H^{\times b}.
\]
The result is independent of $i_0$. Every pair $(H,f)$ occurs: start with $f$ and add displacements in blocks of $b$ entries from a minimal generating set for $H$. This uses $1+\lceil\mu(H)/b\rceil$ arms. Conversely $r$ arms display at most $(r-1)b$ generators, proving minimality. For simultaneity take the raw arm for every tuple of $\mathfrak m^{\times b}$. Represent each coset by the subfamily of \emph{all} its tuples; their differences generate precisely $H$. Inclusion realizes \eqref{eq:order}, and composite inclusions give the actual composite maps. The join of $(H,f),(J,g)$ is the pushout with direction $H+J+(f_\nu-g_\nu:1\le\nu\le b)$ and offset $f$. A common lower object exists just when the two cosets meet; their meet then has direction $H\cap J$ and any point of that intersection of cosets as offset.

For a fixed zero arm and tuples $f_i$, put $I_i=(f_{i,1},\ldots,f_{i,b})$. For every subset $S$, including the empty subset, the integral joint algebra is $Q_{\sum_{i\in S}I_i}$ with \emph{the same} baseline $A$. On the other hand, first taking $J_j$ on each arm and then its pushout gives $J_j(A)$: the maps in \eqref{eq:arms} are identical surjections on these layers. The comparison at $j=s$ is $T\twoheadrightarrow T/\sum_{i\in S}I_i$, and at the other layers is an isomorphism. Its exact integral loss is $|N_A|/|N_{Q_{\sum I_i}}|=p^{\dim_k\sum_{i\in S}I_i}$, naturally for inclusions of subsets. These are not consequences of commuting $J_j$ with an arbitrary tensor product over $C$: in general they do not commute.

\paragraph{The generator bound.}
We recall a proof of the classical bound $\max_{H\subseteq T}\mu(H)=w$ valid in every characteristic. In a monomial order the leading-term ideal of $\mathfrak mH$ contains $\mathfrak m\,\operatorname{in}(H)$: multiply a leading term if the product survives the truncation. Since initial ideals preserve vector-space dimension, $\mu(H)\le\mu(\operatorname{in}H)$. Minimal generators of a monomial ideal form an antichain in the product of $n$ chains $\{0,\ldots,p-1\}^n$. This box has a symmetric chain decomposition \cite{Chains}: in the product of two chains remove the bottom edge followed by the right edge as one chain, and induct on the smaller rectangle with the same middle rank. Applying this to the products of constituent chains gives the assertion by induction on $n$. Each chain meets the central rank once, so an antichain has at most $w$ elements. The ideal $\mathfrak m^e$, $e=\lceil n(p-1)/2\rceil$, has exactly the $w$ monomials of degree $e$ as minimal generators. This argument needs no Lefschetz hypothesis.

\paragraph{Helly upper bound and its attainment.}
By \eqref{eq:order} the set of witnesses is exactly $\bigcap_i(f_i+H_i^{\times b})$. Suppose $r$ cosets have empty intersection minimally under deletion. Pick $x_i$ in all but the $i$th coset. For $i<r$ some coordinate $d_i$ of $x_i-x_r$ lies outside $H_i$, while it lies in all $H_j$ for $j<r$, $j\ne i$. Thus $d_i$ cannot belong to the ideal generated by the other $d_j$. The list minimally generates its ideal. By Nakayama its length $r-1$ is at most $w$.

For equality take $V=\mathfrak m^e/\mathfrak m^{e+1}$ and monomial basis $e_1,\ldots,e_w$, using the same symbols for lifts. In $\mathfrak m^e$ take the inverse images of the coordinate hyperplanes $x_i=0$ and the hyperplane $\sum_i x_i=0$ in $V$. They are ideals because $\mathfrak m$ kills $V$. Use zero offsets for the first $w$ directions; translate the last by $e_1$ in its first coordinate and by zero in all others. The first $w$ equations force the middle coefficients of that coordinate to vanish; the last asks for their sum to be one. Deleting the last admits zero, and deleting $i\le w$ admits the tuple $(e_i,0,\ldots,0)$. All these cosets and witnesses are realized by the same geometric arms. If a family is compatible, its witnesses form a torsor for $(\bigcap_iH_i)^{\times b}$. The sharp bound concerns all marked quotients: raw arms give only points (Helly number two), and zero-offset families always admit zero.

In particular for any $r\ge2$ choose $n$ at $p=2$ so that $w\ge r-1$. Perform this hyperplane construction in an $(r-1)$-dimensional subspace of $V$ (take inverse images of those subspaces, not unrestricted hyperplanes). Section~\ref{sec:four} realizes the resulting deletion-minimal family of size $r$ on the very same genus-three curve with cost four. The ambient algebra and number of labels may grow with $r$. It is the underlying \emph{raw} arm layer maps that agree, not necessarily the layers of the assembled quotient objects.

%% file: recognition.tex
\section{Recovering the marked algebra from finite tests}\label{sec:recognize}
Fix the actual $A,C$ and let $\eta:C\to X'$ be augmented. Suppose $X'$ is finite as an $R$-module and $X'/pX'$ is local Artin with residue field $k$ via augmentation. The latter is automatic for the geometric presentations here since there is only one geometric point; a unique \emph{rational} point alone would not suffice. Write $u:A\to X'$ for the map on basic labels.

\begin{proposition}[Recognition]\label{prop:rec}
Under these hypotheses \eqref{eq:conditions} is equivalent to the conjunction of:
\begin{enumerate}
\item restriction $\operatorname{Hom}_R(X',k[\epsilon]/\epsilon^2)\to\operatorname{Hom}_R(A,k[\epsilon]/\epsilon^2)$ is injective on algebra maps;
\item there is an algebra map $v:X'\to A_s=A/p^sA$ with $vu$ the canonical quotient and $v(\eta(y_\nu))=0$ for all $\nu$.
\end{enumerate}
\end{proposition}
\begin{proof}
Write $\mathfrak n_A,\mathfrak n_X$ for the maximal ideals of the special algebras. The first condition says that the map between the dual tangent spaces, i.e. $\mathfrak n_A/\mathfrak n_A^2\to\mathfrak n_X/\mathfrak n_X^2$, is surjective. Its image generates $\mathfrak n_X$ as an algebra without identity: if $B$ is the image of $A/pA$ in $X'/pX'$, multiplication gives $\mathfrak n_X^j\subset B+\mathfrak n_X^{j+1}$ for every $j\ge1$. Nilpotence gives $\mathfrak n_X\subset B$ and $k\subset B$, hence $u$ is onto modulo $p$. Apply Nakayama to the finite $R$-module $\operatorname{coker}u$. Now $vu$ forces $\ker u\subset p^sA$, so $u\bmod p^s$ is an isomorphism, with specified inverse induced by $v$. The outputs are zero to this precision. Conversely \eqref{eq:conditions} gives injectivity by surjectivity of $u$ and supplies $v$ by the indicated quotient isomorphism. The first test quantifies over all first-order maps, not just one point evaluation.
\end{proof}

\begin{proposition}[Reconstruction]\label{prop:reconstruct}
For nonzero $z\in T$ set $J_z=\operatorname{Ann}_T(z)$ and $D_z=Q_{J_z}/p^{s+1}Q_{J_z}$. For an object $(H,f)$ recognized above, the universal basic map $A\to D_z$ extends to $X'$ iff $z\in\operatorname{Ann}_T(H)$. If it extends, its output determines $f+J_z^{\times b}$. Hence the successful tests recover $H$ as the intersection of their $J_z$ and the actual marking as the intersection of their reported cosets. The least size of a nonempty successful intersection representation of a known object is $\mu(\operatorname{Ann}_T(H))\le w$.
\end{proposition}
\begin{proof}
Here $J_z\subseteq\mathfrak m$. The kernel of $A\to D_z$ is $\iota(J_z)+p^{s+1}A$; its second summand is $p^{s+1}R$ and intersects $N_A$ in zero. The map factors uniquely through $Q_H$ iff $H\subseteq J_z$. It reads the output coefficients without loss in $\mathfrak m/J_z$. Put $\Omega=\prod a_j^{p-1}$. The pairing $\langle u,v\rangle=[\Omega](uv)$ is perfect by complementary monomials, and $L^\perp=\operatorname{Ann}(L)$ for any ideal $L$: for $z\in L^\perp$, $x\in L$, and $t\in T$, $\langle zx,t\rangle=\langle z,xt\rangle=0$, hence $zx=0$. Thus double annihilation returns $L$. The intersection of the successful $J_z$ is $\operatorname{Ann}(\operatorname{Ann}(H))=H$, and the coset intersection is its Cartesian power translated by the actual $f$. It suffices to test one representative per projective line in the finite vector space $T$. A selection gives the same intersection iff its directions generate $\operatorname{Ann}(H)$, by double annihilation again. This ideal contains $\Omega$ and is nonzero. Nakayama gives the stated minimum, attained at the upper bound for $H=\operatorname{Ann}(\mathfrak m^e)$. This is a representation size and not an adaptive query bound for unknown inputs.
\end{proof}

Together the propositions finish Theorem~\ref{th:cat}. They require the maps $A,C$ to be given: they do not discover a common marking by inspecting unmarked rings. The construction fixes one prescribed height; it does not characterize simultaneous control of several heights. The optimal pole degree outside the binary first layer is not determined here.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\medskip\noindent When using a result from this paper, please cite the relevant theorem and the version of the paper used.

\input{references}

%% file: example.tex
\appendix
\section{Three marked quotients in two variables}\label{app:example}
The smallest example where pairwise compatibility misses a joint obstruction separates the algebraic precedent from the geometric assertion. Take $T=\mathbb F_2[a,b]/(a^2,b^2)$, one output, and the three cosets
\[
 \operatorname{Ann}(a),\qquad \operatorname{Ann}(b),\qquad
 a+\operatorname{Ann}(a+b).
\]
This abstract example appears in \cite[\S3.2]{DJ}. The intersections for pairs are witnessed by $0,a,b$ respectively: $0$ satisfies the first two, $a$ the first and third, $b$ the second and third. The first two together force multiplication by $a+b$ to give zero; the last forces it to give $ab\ne0$. In the integral realization, each direction is a two-dimensional ideal, $(a)$, $(b)$, or $(a+b)$. The three rings are the corresponding $Q_H$, with their different specified $C$-arrows. Each loses a factor $2^2$ from the order of its augmentation group; that number alone cannot decide common compatibility. On the explicit curve of Section~\ref{sec:four}, each pair has a marked map from the full $A$ and the triple has none, although assigning $1$ to every function is a solution of every system.

%% file: main.bbl
\begin{thebibliography}{9}
\bibitem{LL} Chunqing Liu and Chuyu Liu, \emph{Roots of unity on curves in mixed characteristic: pole bounds and polynomial translations}, \href{https://hexagonmath.org/abs/2701.00005v1}{Hexagon 2701.00005v1} (2027).
\bibitem{Wat} Junzo Watanabe, The Dilworth number of Artinian rings and finite posets with rank function, \emph{Adv. Stud. Pure Math.} \textbf{11} (1987), 303--312. \href{https://doi.org/10.2969/aspm/01110303}{doi:10.2969/aspm/01110303}.
\bibitem{Chains} N. G. de Bruijn, C. van Ebbenhorst Tengbergen and D. Kruyswijk, On the set of divisors of a number, \emph{Nieuw Arch. Wisk.} (2) \textbf{23} (1951), 191--193.
\bibitem{HWW} Tadahito Harima, Akihito Wachi and Junzo Watanabe, The EGH conjecture and the Sperner property of complete intersections, \emph{Proc. Amer. Math. Soc.} \textbf{145} (2017), 1497--1503. \href{https://arxiv.org/abs/1601.06928v1}{arXiv:1601.06928v1}.
\bibitem{BW} German M. Brodskii and Robert Wisbauer, General distributivity and thickness of modules, \emph{Arab. J. Sci. Eng. Sect. C} \textbf{25} (2000), no.~2, 95--128. \href{https://www.math.uni-duesseldorf.de/~wisbauer/thick.pdf}{Author version}.
\bibitem{DS} M\'aty\'as Domokos and Endre Szab\'o, Helly dimension of algebraic groups, \emph{J. Lond. Math. Soc.} (2) \textbf{84} (2011), 19--34. \href{https://doi.org/10.1112/jlms/jdq101}{doi:10.1112/jlms/jdq101}.
\bibitem{DJ} Konrad K. Dabrowski, Peter Jonsson, Sebastian Ordyniak, George Osipov and Magnus Wahlstr\"om, \emph{Towards a parameterized approximation dichotomy of MinCSP for linear equations over finite commutative rings}, \href{https://arxiv.org/abs/2410.09932v2}{arXiv:2410.09932v2} (2024).
\bibitem{Ma} Rongchao Ma, \emph{Protected structures and protection systems}, \href{https://hexagonmath.org/abs/2701.00085v1}{Hexagon 2701.00085v1} (2027).
\end{thebibliography}
